\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,bookmarks=false]{hyperref}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\PP}{\mathcal P}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\title{Factor membership from Laurent prefixes\\
with partial information on the factor degrees}
\author{Pengcheng Chen}\date{30 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Suppose a squarefree monic polynomial over $\C[S]$ splits at infinity
with pole orders bounded by $H$. For any prescribed collection of
possible partitions into irreducible factor degrees, we determine the
sharp uniform prefix depth for assigning labelled branches to their
monic factors. For a reducible profile the answer depends only on the
product of the two largest degrees. We recover the factors by linear
systems on individual labels, without enumerating root subsets or
factoring a reconstructed polynomial. We also separate the costs of
deciding reducibility and returning unnamed blocks.
\end{abstract}

\section{Observations and costs}
Let $t=S^{-1}$, $d\ge2$, $H\ge1$ integers. The unknown input is
\[
 f(S,z)=\prod_{i=1}^d(z-x_i)\in\C[S,z],\qquad
 x_i\in\C((t)),\quad \ord_t x_i\ge-H ,
\]
where the $x_i$ are distinct. We use $\ord_t 0=+\infty$.
The labels are fixed and arbitrary. At an integer depth $L\in\Z_{\ge0}$ one knows
$y_i=\sum_{j=-H}^L [t^j]x_i\,t^j$ for every label. The same prefix
can occur more than once. No coefficients of $f$ are given.
Labels carry no information about later coefficients. In particular,
two completions may assign different branches to the same label
when the observed prefixes coincide. In the unnamed partition one
forgets only the names of the blocks. Labels with tied prefixes
remain distinct. For the decision problem the multiset retains
multiplicities but carries no labels.
By integrality, the monic irreducible factors over $\C(S)$ belong
to $\C[S,z]$.

A \emph{profile} $\lambda=(a_1\ge\cdots\ge a_q)$ lists their
$z$-degrees. We are given only a nonempty set $\PP$ of allowed
profiles of $d$. It is promised that the true profile belongs to it.
Define
\[
 M(\lambda)=
 \begin{cases}
 d & q=1,\\
 a_1 a_2 & q\ge2,
 \end{cases}
 \qquad M=\max_{\lambda\in\PP} M(\lambda).
\]
The costs below count the last Laurent exponent read, not the
number of coefficients. Depth zero includes the constant terms.
A constant answer requires no observations at all.

\begin{theorem}\label{main}
The sharp uniform depth for outputting the actual monic irreducible
factor of every label is
\[
                        L=(M-1)H.
\]
For just the partition of the labels into unnamed blocks, the same
formula holds except for either singleton promise
$\PP=\{(d)\}$ or $\PP=\{(1,\ldots,1)\}$, when the answer is fixed.
If the promise permits both irreducible and reducible inputs, the
sharp depth for the single decision of reducibility is $(d-1)H$,
even from the unlabelled multiset. Otherwise that decision is fixed.
The nontrivial lower bounds hold already for polynomials with integral
coefficients and real Laurent branches.
\end{theorem}

For example, in degree six the costs for actual labelled factors are
\[
\begin{array}{c|ccccc}
 \lambda&(5,1)&(4,2)&(3,3)&(3,2,1)&(2,2,2)\\ \hline
 L/H &4&7&8&5&3 .
\end{array}
\]
In particular, knowing just the number $q\ge2$ of factors yields
$L/H=\lfloor(d-q+2)^2/4\rfloor-1$. Leave $q-2$ singletons and
balance the two remaining degrees to attain the maximum. With only
a positive integral cap $h<d$ on every degree one gets
$L/H=\min(h^2,\lfloor d^2/4\rfloor)-1$. Use two parts of size $h$
when $2h\le d$, filling the rest with ones, and a balanced pair
otherwise.

Without any promise the formula becomes
$H\max(d-1,\lfloor d^2/4\rfloor-1)$, as in the working
note~\cite{Membership}. We use its two-factor extremizers below.
Searching for the smallest remaining factor yields the
profile-dependent upper bound. We include the proofs of the
bounds and the extremal constructions in full.
We also give an explicit pair of integer inputs for every mixed
promise. The algorithm is given a sufficient depth. It assumes the promise
and leaves open the optimal depth for reconstructing $f$ alone
under an arbitrary promise. For example, swapping two tied labels
preserves $f$ even when it changes the answer to the membership
problem.

For related recombination problems with a given bivariate polynomial
see Lecerf~\cite{Lec} and Weimann~\cite{Wei}. Here $f$ is unavailable
and two different labels may have identical input strings. The
depth problem concerns what is determined by those strings.

\section{A linear search using individual labels}
For a trial degree $s$ consider
\[
 g(S,z)=z^s+\sum_{j=1}^s b_j(S)z^{s-j},\qquad \deg_S b_j\le jH.
\]
Every true degree-$s$ monic factor has these bounds by elementary
symmetric functions. Say that $g$ \emph{matches} label $i$ when
\begin{equation}\label{test}
            \ord_t g(S,y_i)\ \ge\ L+1-(s-1)H .
\end{equation}
This criterion is unchanged if $y_i$ is replaced by $x_i$, since
factoring a difference of powers gives the same order bound for
$g(S,x_i)-g(S,y_i)$. In particular a true factor matches all its own
labels. For one given label this is an affine linear system on
$\sum_{j=1}^s(jH+1)$ coefficients, with $L+H+1$ rows obtained by
setting the coefficients from $-sH$ to $L-(s-1)H$ equal to zero.
Equivalently, with $Y_i=t^H y_i$, test
$t^{sH}g(t^{-1},t^{-H}Y_i)\equiv0\pmod{t^{L+H+1}}$.

\begin{lemma}\label{res}
Let $F$ be a true irreducible factor of degree $a$. If $g$ matches
at least $u$ labels of $F$ and
\[
                   u(L+H+1)>asH,
\]
then $F$ divides $g$.
\end{lemma}
\begin{proof}
In $\Res_z(F,g)$ the matched terms have order at least
$L+1-(s-1)H$, while the others have order at least $-sH$.
Their product has order at least $u(L+H+1)-asH>0$.
A polynomial in $S$ cannot have strictly positive order at infinity
unless it vanishes. Irreducibility gives the assertion.
\end{proof}

Assume $L\ge(M-1)H$ and let $R$ initially contain all labels. Maintain
that $R$ is a union of whole true factors. At each stage put $n=|R|$.
\begin{enumerate}
\item For $s=1,\ldots,n-1$ in order, test \eqref{test} separately
for the labels of $R$. At the first solvable system take any solution
$g$. Let $J$ be all its matches in $R$.
\item If such a solution was found and $|J|\ge s$, output $g$ on
$J$, remove $J$ and restart. If $|J|<s$, stop the search immediately without
trying another solution. In this case or if no
system was solvable, output the polynomial part in $S$ of
$\prod_{i\in R}(z-y_i)$ on all remaining labels and stop.
\end{enumerate}

\begin{proof}[Proof of the upper bound]
If at least two factors remain, let $b$ be their smallest degree.
For every remaining factor of degree $a$ and $s\le b$, we have
$as\le a_1a_2\le M$ for the original profile. Indeed there is
another remaining block of degree at least $b$. Thus even one match
forces divisibility by that factor, by Lemma~\ref{res}. No smaller
$s$ can occur, and a true factor of degree $b$ supplies a solution.
At $s=b$ every chosen solution must equal a true factor by monicity.
It matches exactly that block, since a different block would force a
second divisor. This proves the invariant and the removal step.

Now suppose just one factor remains. Its degree $n$ is at most
$M$, by the single-block definition for an irreducible input and
by $n\le a_1\le a_1a_2$ otherwise. For $s<n$ a trial matching
one label cannot match $s$ labels. Lemma~\ref{res} with $a=n$
and $u=s$ would imply divisibility by a larger factor. This proves that the stopping rule is correct, including when
$n=1$ and the search range is empty. Now $L\ge(n-1)H$ determines the remaining
factor. Indeed each unread term in any coefficient of the product
has order at least $L+1-(n-1)H>0$. The polynomial part takes all
terms of order at most zero. This proves reconstruction also for a
single irreducible input.

The system for a fixed $(i,s)$ never changes during the search.
Remembering its first solution or its inconsistency gives at most
$d(d-1)$ distinct linear systems. All the tests and products take
polynomially many exact field operations and equality tests in
$d,H$ at the stated depth. This makes no bit-complexity claim.
Computing $M$ from a supplied list separately requires reading it.

For the decision alone, as in \cite{Decision}, the same product
argument at depth $(d-1)H$ recovers $f$ from the multiset. Hence
reducibility is determined.
\end{proof}

\paragraph{Why the match count is needed.}
For any $s\ge2$ put $n=d=s+1$, $X=S^H$ and
\[
 B=\prod_{i=1}^{s-1}(z-iX),\qquad
 g=zB+1,\qquad f=(z-(s+1)X)g+B .
\]
The scaled roots $t^Hz$ have the distinct initial values
$0,1,\ldots,s-1,s+1$. In the scaled equation the perturbations
start at order at least $2H$, so each root in $z$ differs from
its centre by $O(t^H)$. A polynomial root would therefore be
its centre. At $0$ the value is
$-(s+1)X+(-1)^{s-1}(s-1)!X^{s-1}\ne0$, also for $s=2$.
At the other centres the values are $(i-s-1)X$ for $1\le i<s$
and $B((s+1)X)$ at the last centre, all nonzero.
Thus no factor is linear. If two nonconstant factors existed, one would miss the
slope $1$. Its value at $X$ would have degree at least $2H$,
whereas $f(S,X)=-sX$. This proves irreducibility.

At the sharp depth $L=sH$ for this input, the false trial $g$
matches all $s-1$ branches with slopes $1,\ldots,s-1$. Indeed
at any such root $z$ of $f$,
\[
 B=-\frac{z-(s+1)X}{z(z-(s+1)X)+1},\qquad
 g=\frac{1}{z(z-(s+1)X)+1}.
\]
Thus $\ord_t g=2H\ge H+1$, and the resultant lemma forbids a
further match. For $s=2$ this is a first solvable trial, since
a linear match is impossible by Lemma~\ref{res}. For larger $s$
the example concerns the trial itself, irrespective of earlier
solutions.

\paragraph{An optional decision algorithm.}
After recovering $f$, one can count its factors by the standard
constant-residue test \cite{Lec,Wei}. For completeness take all
$G$ of $z$-degree below $d$ and $S$-degree at most $(d-1)H$.
Solve the homogeneous linear system
\[
  f_z(f_zG_S-f_SG_z)-(f_z f_{Sz}-f_S f_{zz})G
  \equiv 0 \pmod f .
\]
The dimension equals the number of factors. In fact, at any root
$x_i$, division of the left side by $f_z^3$ gives the derivative
in $S$ of $G(S,x_i)/f_z(S,x_i)$. The constants of
$\C((t))$ under $-t^2\,d/dt$ are $\C$. A constant residue on
one root of a factor $F$ implies $F\mid G-c_F f_z$, so the same
constant works throughout the block. Conversely the polynomials
$(f/F)F_z$ satisfy the degree bounds and realize the individual
block indicators as residues. Evaluation is injective in degree
below $d$, proving the dimension assertion. Monic division in $z$
and linear algebra suffice.

\section{Sharp examples with a prescribed profile}
For a nonempty finite set $I$ of distinct integers put
\[
            F_{I,C}(S,z)=\prod_{i\in I}(z-iS^H)+C,
                         \qquad 0\ne C\in\Z.
\]
It is irreducible. A proper monic factor would take nonzero constant
values at the centres. Any two such values differ by a multiple of
$S^H$ and so are equal. Subtracting the common value gives too many
distinct roots for its degree. For a singleton the factor is linear.
The change $y=t^H z$ gives a simple initial root at each $i$,
so all Laurent expansions are real. We use simple-root lifting
throughout. Each successive coefficient is determined linearly with
multiplier equal to the derivative of the initial polynomial.

\begin{prop}\label{mixed}
Given any reducible profile $\lambda$, there is an input of profile
$\lambda$ and an irreducible input whose corresponding roots first
differ at depth $(d-1)H$. The polynomials can be chosen over
$\Z[S]$ with all Laurent coefficients integral.
\end{prop}
\begin{proof}
Fix $d$ integer slopes $u_1=0$ and $u_i=4^{i-2}$ for $2\le i\le d$.
Put
\[
 D_i=\prod_{j\ne i}(u_i-u_j),\qquad
 N=\operatorname{lcm}_{1\le i\le d}D_i^2,\qquad
 K=1+\sum_{i=1}^d |N/D_i|.
\]
Split the slopes into disjoint sets $I_j$ of the prescribed sizes.
Use $F=\prod_j F_{I_j,KN}$ and $F+N$. The first has the prescribed
profile by the centre argument and distinct slopes.

First, no nonempty subset of $N/D_2,\ldots,N/D_d$ sums to zero.
Indeed, for $2\le i<d$ the ratio $|D_{i+1}/D_i|$ is
\[
 \prod_{j<i}\frac{u_{i+1}-u_j}{u_i-u_j}
 \prod_{j>i+1}\frac{u_j-u_{i+1}}{u_j-u_i}
 \ \ge\ 4\left(1-\sum_{a\ge1}4^{-a}\right)>2.
\]
The first product contains the factor $4$ at $j=1$. The second
is bounded below by the product of $1-4^{-(j-i-1)}$ over its
indices, which is at least one minus the sum of the subtracted
terms. The first selected summand in absolute-value order thus
dominates the entire remaining tail. Each nonempty subset sum has
absolute value strictly less than $K$.

In the scaled equation $t^{dH}F(t^{-1},t^{-H}y)=0$, substitute
$y=u_i+D_i v$ and divide by $D_i^2$. The unperturbed product of
the $y-u_j$ becomes $v$ plus higher powers with integer
coefficients. Every other term after division has integer
coefficients divisible by $K$ and positive $t$-order. The solution
$v(0)=0$ has integral coefficients, all divisible by $K$, by
successive lifting. The same argument for $F+N$ adds the integral
term $(N/D_i^2)t^{dH}$. Its scaled branches remain integral and
the first change in each full scaled root $\xi_i=t^H x_i$ is
\[
                   -(N/D_i)t^{dH}.
\]
This gives exactly the claimed depth back in $z$.

If $F+N$ were reducible, one proper monic factor would use a
nonempty subset of slopes omitting $u_1$. The sum of its scaled
roots is $t^H$ times a polynomial in $t^{-1}$, so its coefficient
of $t^{dH}$ is zero. Modulo $K$ that coefficient equals the
negative of the corresponding subset sum of $N/D_i$, impossible.
This proves irreducibility over $\C(S)$, including $d=2$.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{main}]
For the irreducible profile alone, two distinct nonzero choices
of $C$ in $F_{I,C}$ with $|I|=d$ show sharpness for the actual
factor. At slope $i$ the coefficient of $t^{(d-1)H}$ is
$-C/\prod_{j\in I\setminus\{i\}}(i-j)$, with all earlier terms
independent of $C$.
The unnamed partition is then fixed. If the promise admits both types,
Proposition~\ref{mixed} gives the decision obstruction and the same
obstruction for the partition, regardless of which reducible profile
is allowed.

For a reducible profile with largest degrees $l\ge k\ge2$, use
the extremal contact construction of \cite{Membership}. We make
the parameter choice explicit. With $y=t^H z$, set
\[
 A=\prod_{i=0}^{k-1}(y-i),\qquad B=\prod_{i=k}^{l-1}(y-i),
 \qquad \epsilon=(4l)^{-l}
\]
with the empty product equal to one, and put
\[
 G=A(y)+t^{kH},\qquad
 W=(B(y)G+\epsilon y^l)/(1+\epsilon).
\]
The polynomials $g=t^{-kH}G$, $w=t^{-lH}W$ are monic over $\mathbb Q[S]$.
The two initial polynomials have simple real roots and only zero
in common. Indeed, at the endpoints of each interval
$[i-1/3,i+1/3]$, $0\le i<l$, the magnitude of $AB$ is at least
$3^{-l}$ and that of $\epsilon y^l$ is at most $4^{-l}$.
The sign changes give $l$ distinct roots. At any root of $A$
the perturbation vanishes only for $y=0$.
The small root of $G$ has order $kH$, so evaluating
$W$ at it gives order $klH$. All other roots of $W$ have nonzero
constant term. The two small roots in $z$ therefore have contact
$(kl-1)H$. The polynomials are coprime since a common root would give
$y=0$ and $G(0)\ne0$. For the irreducible factors containing these
roots, let their degrees be $a,b$. All other differences have order
at least $-H$. The resultant has order at least
$(kl-1)H-(ab-1)H$, so $ab\ge kl$. Thus $g,w$ themselves are
irreducible. This pair also shows why strict inequality in
Lemma~\ref{res} matters. At $L=(kl-1)H-1$ the trial $w$ matches
the small branch of $g$, but $L+H+1=klH$ and $g\nmid w$.

When $k=1<l$, take $g=z$ and $w=F_{I,1}$ with $|I|=l$ and $0\in I$.
The branch near zero has order $(l-1)H$, again the required contact.
In both constructions append factors $F_{I,1}$ of the remaining
degrees using integer slopes avoiding all previous initial roots.
For a common positive denominator $N$, replacing each degree-$a$
factor $p$ by $N^a p(S,z/N)$ clears the rational polynomial
coefficients and preserves reality, orders and irreducibility.
Below the claimed depth the two small labels can be exchanged
without changing the observations. A third label in a nonsingleton
block changes which of the exchanged labels it shares a block
with, so even the unnamed partition changes.
Finally for all singleton blocks, depth zero reads each polynomial
root in full. The partition needs no data. Constant terms can vary
without changing any strictly negative powers of $t$.

For clarity, take a profile attaining $M$. If it is reducible
with a nonsingleton block, the label exchange proves both lower
bounds. An all-singleton maximizer forces a singleton promise.
If the single-block profile attains $M$, varying $C$ proves the
factor lower bound, and either the partition is fixed or the mixed
construction proves its lower bound. The decision lower bound
always uses the mixed construction when both answers are possible,
independently of which profile attains $M$.
\end{proof}

\paragraph{An integral degree-six example.}
We give the example of~\cite{Membership}.
Let $X=S^H$, $C=7200$ and take
\[
 g=z(z-3X)(z-4X)+C,\qquad
 w=z(z-2X)(z-12X)+2C=2g-z^3.
\]
Both cubics are irreducible by the centre argument and are distinct.
After scaling, the derivatives at their initial roots in the indicated
order are $12,-3,4$ and $24,-20,120$. Their squares divide $C$ and
$2C$, respectively. The derivative-one lift in Proposition~\ref{mixed},
applied separately to each cubic, thus gives integral Laurent coefficients
on all six branches. Write $x,u$ for the respective branches of slope
zero. Both start with $-600t^{2H}$. Since $w(S,x)=-x^3$ and the product
of the other two linear factors of $w$ at $x$ starts with $24t^{-2H}$,
\[
 x-u=9{,}000{,}000t^{8H}+O(t^{8H+1}).
\]
Swapping these two labels forces depth $8H$ even under the sole
profile $(3,3)$. Under that promise reducibility is fixed. With no
profile restriction the decision depth is $5H$, while membership
still requires $8H$.
\paragraph{Scope.}
The linear systems use the individual prefixes, including the labels.
The result for the sole yes/no question uses only their multiset.
The integral Laurent assertion in Proposition~\ref{mixed} concerns
the decision obstruction. For the general maximal-contact construction
we claim integral polynomial coefficients and real Laurent branches.
The stronger integrality of every series coefficient is a separate issue.

\section*{AI-use disclosure}
This manuscript was primarily generated with the assistance of AI. Independent human verification is not claimed.

\end{document}